\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=1.15in]{geometry}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[colorlinks,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Bs}{\operatorname{Bs}}
\newcommand{\G}{\Gamma_{00}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\divv}{\operatorname{div}}
\begin{document}
\title[The van Geemen--van der Geer conjecture on $\Bs(\Gamma_{00})$]{A proof of the van Geemen--van der Geer conjecture on the base locus of $\Gamma_{00}$}
\author{Ryo Nishimura}
\email{rrnishimura@gmail.com}
\date{December 2026}
\begin{abstract}
We prove the van Geemen--van der Geer conjecture on the base locus of $\G$, the space of sections of $\cO(2\Theta)$ vanishing to order at least four at the origin. An indecomposable complex principally polarised abelian variety of dimension $g\ge4$ is a Jacobian if and only if this base locus contains a surface. On a Jacobian, the difference surface $C-C$ gives one implication. For the converse, we compare the divisors cut out on a base surface by theta translates associated with points in a common fibre of the Gauss map. We show that the symmetric matrix expressing a general point of the surface in second-order Kummer coordinates has rank at most two. Grushevsky's criterion then gives the result. We also give an alternative final step that produces a curve summand of the theta divisor and applies Schreieder's characterisation of Jacobians.
\end{abstract}
\maketitle

\section*{Research process and use of AI}
The statement, the proof and the text of this paper were produced by AI systems, Claude Fable 5.2 (Anthropic) and ChatGPT 6.2 Astra (OpenAI), in the course of the work on the series \emph{Fourier zeros and the Schottky problem} \cite{N}. The author asked for an attack on the global Schottky problem in the setting of that series and did not contribute to the mathematics. The author does not understand the details of the paper, and the proof has not been checked by a human expert.

\section{Introduction}
Let $(A,\Theta)$ be a principally polarised abelian variety (ppav) of dimension $g$ over $\C$, with $\Theta$ a symmetric theta divisor, and let
\[
\G=\{s\in H^0(A,\cO(2\Theta)) : \operatorname{mult}_0 s\ge 4\}.
\]
All sections of $\cO(2\Theta)$ are even, so $\G$ is the space of sections vanishing at $0$ together with their second derivatives; for indecomposable $(A,\Theta)$ it has dimension $2^g-1-g(g+1)/2$. For the Jacobian of a curve $C$ the base locus $\Bs(\G)$ contains the surface $C-C$, and equals it for $g\ge5$ (Welters \cite{W}, Izadi \cite{I}). Van Geemen and van der Geer conjectured the converse; for $g=4$ it was proved by Izadi \cite{I2}.

\medskip\noindent\textbf{Conjecture} (\cite{vGvdG}, see \cite{G1}). \emph{If $(A,\Theta)$ is indecomposable and $\dim\Bs(\G)\ge2$, then $(A,\Theta)$ is a Jacobian.}

\medskip
The stronger statement, that $\Bs(\G)\ne\{0\}$ forces a Jacobian, is false: the Coxeter--Todd abelian sixfold has $253$ isolated base points \cite{G2}. In terms of the Kummer map $K:A\to\PP^{2^g-1}$ given by a basis of $H^0(A,\cO(2\Theta))$, a point $x$ lies in $\Bs(\G)$ if and only if
\begin{equation}\label{eq:base}
K(x)=c\,K(0)+\sum_{i,j}c_{ij}\,\partial_i\partial_jK(0)
\end{equation}
for a constant $c$ and a symmetric matrix $C(x)=(c_{ij})$, the \emph{coefficient matrix} of $x$. Grushevsky proved the conjecture under a rank condition.

\begin{theorem}[Grushevsky \cite{G1}, Theorem 1]\label{thm:G}
Let $(A,\Theta)$ be an indecomposable ppav. If there is a point $x\neq0$ of $\Bs(\G)$ whose coefficient matrix has rank at most two, then $(A,\Theta)$ is a Jacobian.
\end{theorem}

In \cite{G1} the matrix is written as the symmetric product of two vectors $U,V$, and the case of rank one, $U=V$, is allowed by the statement but not discussed separately. In that case the identity on which the proof in \cite{G1} rests, \cite[(7)]{G1}, is immediate: by \eqref{eq:identity} below, $F(z)=\theta(z+x)\theta(z-x)$ equals $c\,\theta^2+2\theta\,\theta_{UU}-2\theta_U^2$, so on $\Theta$ one has $F=-2\theta_U^2$ and $\partial_UF=-2\theta_U\theta_{UU}$, whence
\[
\theta_{UU}(z)\,\theta(z+x)\theta(z-x)=\theta_U(z)\bigl(\theta_U(z+x)\theta(z-x)+\theta(z+x)\theta_U(z-x)\bigr)\qquad(z\in\Theta),
\]
which is \cite[(7)]{G1}. This is equation (1.7) of \cite{K} with shift $x\neq0$ and direction of differentiation $U\neq0$; it involves no second vector, and \cite[Theorem 1.1(C)]{K} shows that $(A,\Theta)$ is a Jacobian.

Our result removes the rank condition for base loci of dimension two.

\begin{theorem}\label{thm:main}
Let $(A,\Theta)$ be an indecomposable ppav of dimension $g\ge3$ and let $Y\subset\Bs(\G)$ be an irreducible surface. Then the coefficient matrix $C(x)$ has rank at most two for general $x\in Y$.
\end{theorem}

\begin{corollary}\label{cor:main}
Let $(A,\Theta)$ be an indecomposable ppav. If $\dim\Bs(\G)\ge2$, then $(A,\Theta)$ is the Jacobian of a curve. Consequently, for $g\ge4$, an indecomposable ppav is a Jacobian if and only if $\dim\Bs(\G)\ge 2$.
\end{corollary}

\begin{proof}
A base locus of dimension at least two contains an irreducible surface, and for $g\le 3$ every indecomposable ppav is a Jacobian. Apply Theorems \ref{thm:main} and \ref{thm:G}. The converse is the inclusion $C-C\subset\Bs(\G)$.
\end{proof}

In Section \ref{sec:second} we give a second proof of Corollary \ref{cor:main}, in which Theorem \ref{thm:G} is replaced by Schreieder's characterisation of Jacobians by a curve summand of the theta divisor \cite{S} (Theorem \ref{thm:N}); it does not use the trisecant theorem \cite{K}. Conversely, a reader who only wants Corollary \ref{cor:main} and accepts Theorem \ref{thm:G} can skip Lemma \ref{lem:rankone} and Section \ref{sec:second}; see Remark \ref{rem:short}.

Corollary \ref{cor:main} is a geometric solution of the Schottky problem, of the same kind as the characterisation of Jacobians by trisecants of the Kummer variety \cite{K}: it characterises Jacobians among indecomposable ppav's, but it does not give equations for the Jacobian locus.

\subsection*{Idea of the proof}
For $x\in\Bs(\G)$ and $\zeta\in\Theta$, the number $\theta(\zeta+x)\theta(\zeta-x)$ is a quadratic form, with matrix $C(x)$, in the gradient of $\theta$ at $\zeta$. Hence it depends on $\zeta$ only through the image of $\zeta$ under the Gauss map $\Gamma$ of $\Theta$ and the length of the gradient. Read on a base surface $Y$, it says that the curve $Y\cap(\Theta-\zeta)+Y\cap(\Theta+\zeta)$ is the same for all points $\zeta$ of a fibre of $\Gamma$ (Lemma \ref{lem:fibre}). If the rank of $C(x)$ is at least three at a general point of $Y$, the two curves $Y\cap(\Theta-\zeta)$ and $Y\cap(\Theta+\zeta)$ meet only at the origin (Proposition \ref{prop:origin}; points of rank one on $Y$ need a separate argument, Lemma \ref{lem:rankone}). After blowing up the origin the two curves are still each connected, by the Hodge index theorem, and any third curve $Y\cap(\Theta-\zeta')$ from the same fibre, being contained in their union and passing only once through each point where they meet, must coincide with one of them (Proposition \ref{prop:split}). So the divisor $Y\cap(\Theta-\zeta)$, and with it the class of $\zeta$ in a quotient of $A$ of dimension at least two, is determined up to sign by $\Gamma(\zeta)$. This produces a non-zero holomorphic two-form on $\PP^{g-1}$, which is absurd. For Jacobians the rank is two, the two curves meet in many points, and the different points of a Gauss fibre correspond to the different ways of splitting a canonical divisor in two halves (Remark \ref{rem:jac}).

The comparison of theta translates over a single fibre of the Gauss map was motivated by the Gauss trace, a sum over such fibres, introduced in Part II of \cite{N}, and by the tests for Jacobians on a single Gauss fibre in Part V. That the corresponding product sections $x\mapsto\theta(\zeta+x)\theta(\zeta-x)$ are proportional on the base locus follows already from \cite[Lemma 6.1]{ACS}. The proof below is independent of \cite{N}.

\subsection*{Conventions} Varieties are over $\C$. ``General'' means outside a proper Zariski closed subset. On a normal projective surface we use Mumford's rational intersection numbers of Weil divisors \cite{M}; the Hodge index theorem holds for them, because it holds on a resolution.

\section{Second order theta functions and the Gauss map}
Write $A=\C^g/\Lambda$, let $\theta$ be the Riemann theta function with zero characteristics; from now on $\Theta$ denotes its zero divisor, a symmetric divisor representing the polarisation, and $\theta$ is even. (Any two symmetric representatives differ by translation by a point of order two, so $\cO(2\Theta)$, the space $\G$ and its base locus do not depend on this choice.) Let $\Theta_\sigma$, $\sigma\in(\mathbb Z/2)^g$, be the standard basis of second order theta functions, so that $K=(\Theta_\sigma)_\sigma$ and Riemann's addition formula reads
\begin{equation}\label{eq:riemann}
\theta(z+x)\,\theta(z-x)=\sum_\sigma\Theta_\sigma(z)\,\Theta_\sigma(x).
\end{equation}
For indecomposable $(A,\Theta)$ the vectors $K(0)$, $\partial_i\partial_jK(0)$ $(i\le j)$ are linearly independent and $K$ induces an injection $A/\pm1\to\PP^{2^g-1}$; we use both facts freely. Thus for $x\in\Bs(\G)$ the pair $(c,C(x))$ in \eqref{eq:base} is determined by the vector $K(x)$, and $C(x)\ne0$ if $x\ne0$. Along a subvariety $Y\subset\Bs(\G)$ the entries of $C(x)$ are linear functions of $K(x)$; they are sections of $\cO(2\Theta)|_Y$.

Pairing \eqref{eq:base} with $K(z)$ by \eqref{eq:riemann} and differentiating \eqref{eq:riemann} twice in $x$ at $x=0$ gives, for $x\in\Bs(\G)$ and all $z$,
\begin{equation}\label{eq:identity}
\theta(z+x)\theta(z-x)=c\,\theta(z)^2+2\sum_{i,j}c_{ij}\bigl(\theta(z)\theta_{ij}(z)-\theta_i(z)\theta_j(z)\bigr).
\end{equation}

The Gauss map $\Gamma:\Theta\dashrightarrow\PP^{g-1}=\PP(T_0A^*)$ sends a smooth point $\zeta$ to $[\nabla\theta(\zeta)]$. Since $\Theta$ is ample and irreducible, $\Gamma$ is dominant and generically finite; let $N$ be its degree. As $\theta$ is even, $\Gamma(-\zeta)=\Gamma(\zeta)$. For a smooth point $\zeta$ the differential of $\Gamma$ is the map $T_\zeta\Theta\to T_0A^*/\C\nabla\theta(\zeta)$, $u\mapsto\Hess_\zeta\theta\cdot u$. Hence:

\begin{lemma}\label{lem:unram}
Let $\zeta$ be a smooth point of $\Theta$ at which $\Gamma$ is unramified. If $w\in T_\zeta\Theta$ and $\Hess_\zeta\theta\cdot w\in\C\,\nabla\theta(\zeta)$, then $w=0$.
\end{lemma}

For a general $v\in\PP^{g-1}$ the fibre $\Gamma^{-1}(v)$ consists of $N$ smooth points of $\Theta$ at which $\Gamma$ is unramified, and it avoids any given proper closed subset of $\Theta$.

\begin{lemma}[fibre identity]\label{lem:fibre}
Let $x\in\Bs(\G)$ and let $\zeta$ be a smooth point of $\Theta$ with $\nabla\theta(\zeta)=\lambda v$. Then
\[
\theta(\zeta+x)\,\theta(\zeta-x)=-2\lambda^2\,C(x)(v,v).
\]
\end{lemma}
\begin{proof} Put $z=\zeta$ in \eqref{eq:identity} and use $\theta(\zeta)=0$. \end{proof}

\section{The curves $D_\zeta$ on a base surface}
From now on $(A,\Theta)$ is indecomposable of dimension $g\ge3$ and $Y\subset\Bs(\G)$ is an irreducible surface. Let $\nu:Y^\nu\to Y$ be the normalisation and $H=\nu^*\Theta$, an ample class. For $\zeta\in\Theta$ let
\[
D_\zeta=\nu^*(\Theta-\zeta)=\divv\bigl(x\mapsto\theta(\zeta+x)\bigr),
\]
a Cartier divisor on $Y^\nu$, defined when $Y\not\subset\Theta-\zeta$. This holds for general $\zeta\in\Theta$: otherwise $\Theta\subset\Theta-y$ for all $y\in Y$, so $Y=\{0\}$. Since $\theta(\zeta-x)=\theta(x-\zeta)$, the divisor $D_{-\zeta}$ is the divisor of $x\mapsto\theta(\zeta-x)$. All $D_\zeta$ are numerically equivalent to $H$.

\begin{corollary}\label{cor:delta}
For general $v\in\PP^{g-1}$ and every $\zeta\in\Gamma^{-1}(v)$,
\[
D_\zeta+D_{-\zeta}=\Delta_v:=\divv\bigl(x\mapsto C(x)(v,v)\bigr).
\]
In particular $D_\zeta+D_{-\zeta}=D_{\zeta'}+D_{-\zeta'}$ whenever $\Gamma(\zeta)=\Gamma(\zeta')=v$.
\end{corollary}
\begin{proof} By Lemma \ref{lem:fibre} the sections $x\mapsto\theta(\zeta+x)\theta(\zeta-x)$ and $x\mapsto C(x)(v,v)$ of $\nu^*\cO(2\Theta)$ differ by a non-zero constant; they are not identically zero for general $v$. \end{proof}

Let
\[
\mathcal K=\{v\in\PP^{g-1} : C(x)v=0\ \text{for some}\ x\in Y\setminus\{0\}\ \text{with}\ \rk C(x)\ge2\}.
\]
\begin{lemma}\label{lem:K}
Suppose that $\rk C(x)\ge3$ for general $x\in Y$. Then $\dim\overline{\mathcal K}\le g-2$.
\end{lemma}
\begin{proof} The set of pairs $(x,v)$ with $x\in Y\setminus\{0\}$, $\rk C(x)\ge2$ and $C(x)v=0$ has dimension at most $2+(g-4)$ over the open set where $\rk C(x)\ge3$, and at most $1+(g-3)$ over the set of points of rank two, which is contained in the proper closed subset $\{x\in Y:\rk C(x)\le2\}$ of dimension at most one. \end{proof}

Points of rank one are treated separately. A symmetric matrix of rank one is of the form $U\otimes U$, $c_{ij}=U_iU_j$, with $0\ne U\in T_0A$. Recall that $\Theta$ is normal \cite{EL}, so its singular locus has dimension at most $g-3$. Let $\mathcal R\subset\Theta$ be the closure of the set of smooth points at which $\Gamma$ is ramified, a proper closed subset.

\begin{lemma}[base points of rank one]\label{lem:rankone}
\begin{enumerate}
\item Let $x\ne0$ be a point of $\Bs(\G)$ with $C(x)=U\otimes U$, and let $N_x=\Theta\cap(\Theta-x)\cap(\Theta+x)$. Then $\partial_U\theta$ vanishes on $N_x$, and every irreducible component of $N_x$ of dimension $g-2$ is either an irreducible component of $\mathcal R$ or invariant under translation by a positive-dimensional abelian subvariety of $A$.
\item Let $R_1\subset\Bs(\G)\setminus\{0\}$ be a constructible set of points of rank one with $\dim R_1\le1$. Then $\bigcup_{x\in R_1}N_x$ is contained in a closed subset of $\Theta$ of dimension at most $g-2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) For $C(x)=U\otimes U$ the identity \eqref{eq:identity} reads
\[
F(z):=\theta(z+x)\theta(z-x)=c\,\theta^2+2\,\theta\,\theta_{UU}-2\,\theta_U^2 ,
\]
where the subscripts denote derivatives in the direction $U$. If $\zeta\in N_x$ then $\theta(\zeta)=0$ and $F(\zeta)=0$, so $\theta_U(\zeta)=0$. The zero locus of $\theta_U$ on $\Theta$ is the support of an effective Cartier divisor ($\Theta$ is not invariant under translations along $U$), so it has pure dimension $g-2$, and a component $T$ of $N_x$ of dimension $g-2$ is one of its components. Both factors of $F$ vanish on $T$, so $dF=0$ on $T$. On the other hand, at a point where $\theta=\theta_U=0$,
\[
dF=2c\,\theta\,d\theta+2\,\theta_{UU}\,d\theta+2\,\theta\,d\theta_{UU}-4\,\theta_U\,d\theta_U=2\,\theta_{UU}\,d\theta .
\]
Hence $\theta_{UU}=0$ at the smooth points of $\Theta$ lying on $T$, which are dense in $T$. Let $\zeta\in T$ be general. If the function $\theta_U|_\Theta$ vanishes to order at least two along $T$, then $d\theta_U(\zeta)$ is proportional to $d\theta(\zeta)$, that is, $\Hess_\zeta\theta\cdot U\in\C\nabla\theta(\zeta)$ with $0\ne U\in T_\zeta\Theta$; by Lemma \ref{lem:unram}, $\Gamma$ is ramified at $\zeta$, so $T\subset\mathcal R$, and $T$ is a component of $\mathcal R$ because $\dim T=g-2$. Otherwise $T$ is smooth at $\zeta$ with tangent space $\{d\theta=0,\ d\theta_U=0\}$, which contains $U$ since $\theta_U(\zeta)=\theta_{UU}(\zeta)=0$. So the constant vector field $U$ is tangent to $T$ at its general points; it therefore preserves the ideal of $T$, and $T$ is invariant under the translations $z\mapsto z+tU$, $t\in\C$. The stabiliser of $T$ in $A$ is a closed algebraic subgroup, so it contains the Zariski closure of $\{tU\}$, a positive-dimensional abelian subvariety.

(2) For an abelian subvariety $B\subset A$ of positive dimension let $S_B=\{\zeta\in\Theta:\zeta+B\subset\Theta\}$, a proper closed subset of $\Theta$; a subvariety of $\Theta$ of dimension $g-2$ invariant under $B$ is a component of $S_B$. Since $A$ has countably many abelian subvarieties, the components of $\mathcal R$ and the components of dimension $g-2$ of the sets $S_B$ form a countable set $\mathfrak T$ of subvarieties of $\Theta$ of dimension $g-2$. Let $I=\{(\zeta,x):x\in R_1,\ \zeta\in N_x\}$, a constructible set of dimension at most $g-1$, since $\dim N_x\le g-2$. Write $I$ as a finite union of irreducible locally closed subsets $I'$. Those of dimension at most $g-2$ have images of dimension at most $g-2$ in $\Theta$. Let $\dim I'=g-1$. Then the image of $I'$ in $R_1$ is dense in a curve, and every irreducible component of every non-empty fibre of $I'$ over this curve has dimension at least $g-2$, hence equal to $g-2$; its closure in $\Theta$ is therefore an irreducible component of dimension $g-2$ of some $N_x$, and belongs to $\mathfrak T$ by (1). So the whole image of $I'$ in $\Theta$ is contained in the union of the members of $\mathfrak T$. By Chevalley's theorem this image is constructible, so it contains a non-empty open subset of its closure $Z$, which is irreducible. A non-empty open subset of an irreducible complex variety is not covered by countably many proper closed subsets. Hence $Z\subset T$ for some $T\in\mathfrak T$, and $\dim Z\le g-2$.
\end{proof}

\begin{proposition}\label{prop:origin}
Suppose that $\rk C(x)\ge3$ for general $x\in Y$. Then for general $v$ and every $\zeta\in\Gamma^{-1}(v)$ the divisors $D_\zeta$ and $D_{-\zeta}$ meet only in $\nu^{-1}(0)$. Consequently $0\in Y$, the two divisors have no common component, and every irreducible component of $D_\zeta$ passes through a point of $\nu^{-1}(0)$.
\end{proposition}
\begin{proof}
Let $R_1$ be the set of points of rank one of $Y\setminus\{0\}$; it has dimension at most one. Let $\mathcal N\subset\Theta$ be a closed subset of dimension at most $g-2$ containing $\bigcup_{x\in R_1}N_x$ (Lemma \ref{lem:rankone}). Take $v$ general: outside $\overline{\mathcal K}$ (Lemma \ref{lem:K}), such that all points of $\Gamma^{-1}(v)$ are smooth and unramified, and such that $\Gamma^{-1}(v)$ does not meet $\mathcal N$. Let $\zeta\in\Gamma^{-1}(v)$, $\nabla\theta(\zeta)=\lambda v$, and suppose $x\in Y\setminus\{0\}$ satisfies $\theta(\zeta+x)=\theta(\zeta-x)=0$. The function $F(z)=\theta(z+x)\theta(z-x)$ then vanishes to order at least two at $z=\zeta$. By \eqref{eq:identity} and $\theta(\zeta)=0$,
\[
0=F(\zeta)=-2\lambda^2C(x)(v,v),\qquad
0=dF(\zeta)=2\operatorname{tr}\bigl(C(x)\Hess_\zeta\theta\bigr)\nabla\theta(\zeta)-4\,\Hess_\zeta\theta\cdot C(x)\nabla\theta(\zeta).
\]
Thus $w=C(x)\nabla\theta(\zeta)$ satisfies $\nabla\theta(\zeta)(w)=0$, i.e.\ $w\in T_\zeta\Theta$, and $\Hess_\zeta\theta\cdot w\in\C\nabla\theta(\zeta)$. By Lemma \ref{lem:unram}, $w=0$, that is, $C(x)v=0$. Since $v\notin\mathcal K$, the rank of $C(x)$ is one; but then $\zeta\in N_x\subset\mathcal N$, a contradiction. Hence $D_\zeta\cap D_{-\zeta}\subset\nu^{-1}(0)$. Both divisors are ample and effective on the projective surface $Y^\nu$, so they meet, and each irreducible component of $D_\zeta$ meets $D_{-\zeta}$; the remaining assertions follow.
\end{proof}

\section{Blowing up the origin}
We keep the hypothesis of Lemma \ref{lem:K}: $\rk C(x)\ge3$ for general $x\in Y$. Let $\beta:\widetilde A\to A$ be the blow-up of $0$ with exceptional divisor $P=\PP(T_0A)$, let $Y'$ be the strict transform of $Y$, and let $X$ be the normalisation of $Y'$, with its morphism $\pi:X\to Y^\nu$, an isomorphism outside $\nu^{-1}(0)$. Let $\mathfrak E$ be the pull-back of $P$ to $X$, an effective Cartier divisor, and $F_1,\dots,F_r$ its reduced components; each $F_k$ maps finitely onto a component of the reduced support of the projectivised tangent cone of $Y$ at $0$, a curve in $P$. Below, ``the tangent cone'' means this reduced curve; $\mathfrak E$ itself need not be reduced.

Let $\zeta$ be a smooth point of $\Theta$ with $\Gamma(\zeta)=v$. The hypersurface $\Theta-\zeta$ is smooth at $0$ with tangent hyperplane $\ker v$; its total transform in $\widetilde A$ is $\widetilde H_\zeta+P$, where the strict transform $\widetilde H_\zeta$ meets $P$ in the hyperplane $\PP(\ker v)$. Hence
\begin{equation}\label{eq:strict}
\pi^*D_\zeta=\widetilde D_\zeta+\mathfrak E,\qquad \widetilde D_\zeta:=\widetilde H_\zeta|_X ,
\end{equation}
and $\widetilde D_\zeta$ is an effective Cartier divisor on $X$, numerically equivalent to $\pi^*H-\mathfrak E$.

\begin{lemma}\label{lem:branch}
For general $v$ there is a finite set $P_v\subset\bigcup_kF_k$ such that for every $\zeta\in\Gamma^{-1}(v)$:
\begin{enumerate}
\item $\widetilde D_\zeta$ contains no $F_k$ and $\widetilde D_\zeta\cap\bigcup_kF_k=P_v$;
\item $X$ is smooth at each point of $P_v$, and $\widetilde D_\zeta$ is smooth there;
\item $\widetilde D_\zeta$ is reduced, and each of its irreducible components passes through a point of $P_v$;
\item $\widetilde D_\zeta$ and $\widetilde D_{-\zeta}$ have no common component and, as sets, $\widetilde D_\zeta\cap\widetilde D_{-\zeta}=P_v$ (the two curves may be tangent at these points).
\end{enumerate}
\end{lemma}
\begin{proof}
Let $P_v$ be the preimage in $\bigcup F_k$ of the intersection of the tangent cone with $\PP(\ker v)$. For general $v$ this hyperplane contains no component of the tangent cone, meets each component transversally at smooth points, and $P_v$ avoids the finitely many singular points of $X$, the singular points of $\bigcup F_k$ and the ramification points of the maps from the $F_k$ to their images. This gives (1). Near a point $p\in P_v\cap F_k$ let $s$ be a local equation of $P$ in $\widetilde A$; then $\theta(\zeta+x)=s\cdot h$ with $h$ a local equation of $\widetilde H_\zeta$, and $h|_P=\lambda v$ in suitable linear coordinates. So the restriction of $h$ to $F_k$ is the pull-back of the linear form $v$ under an unramified map onto a curve transversal to $\ker v$: it has a simple zero at $p$. Therefore $dh\neq0$ at $p$ on the smooth surface $X$, which is (2). An irreducible component of $\widetilde D_\zeta$ is the strict transform of a component of $D_\zeta$, which passes through $\nu^{-1}(0)$ by Proposition \ref{prop:origin}; so it meets $\bigcup F_k$, necessarily in $P_v$, where $\widetilde D_\zeta$ is smooth; hence it has multiplicity one. This is (3). Finally $\widetilde D_\zeta\cap\widetilde D_{-\zeta}$ lies over $D_\zeta\cap D_{-\zeta}=\nu^{-1}(0)$, hence in $\bigcup F_k$, hence in $P_v$ by (1), and both curves contain $P_v$.
\end{proof}

\begin{lemma}\label{lem:connected}
For general $v$ and $\zeta\in\Gamma^{-1}(v)$, the curve $\widetilde D_\zeta$ is connected.
\end{lemma}
\begin{proof}
Let $\delta$ be the numerical class $\pi^*H-\mathfrak E$. It is nef: by Lemma \ref{lem:branch}(4) the effective divisors $\widetilde D_\zeta$ and $\widetilde D_{-\zeta}$, both of class $\delta$, have no common component, so an irreducible curve $c\subset X$ is not contained in one of them, and intersecting with that one gives $\delta\cdot c\ge0$. It is big: by Lemma \ref{lem:branch}(4), $\delta^2=\widetilde D_\zeta\cdot\widetilde D_{-\zeta}\ge\#P_v\ge1$. Suppose $\widetilde D_\zeta=D_1+D_2$ with $D_1,D_2$ non-zero, effective, with disjoint supports. Then $D_1\cdot D_2=0$ and $D_i^2=\delta\cdot D_i\ge0$, while $D_1^2+D_2^2=\delta^2>0$; say $D_1^2>0$. By the Hodge index theorem $D_2^2\le0$, so $D_2^2=0$ and $D_2$ is numerically trivial, which is impossible for a non-zero effective divisor.
\end{proof}

\begin{proposition}\label{prop:split}
For general $v$ and $\zeta,\zeta'\in\Gamma^{-1}(v)$, either $D_{\zeta'}=D_\zeta$ or $D_{\zeta'}=D_{-\zeta}$.
\end{proposition}
\begin{proof}
By Corollary \ref{cor:delta} and \eqref{eq:strict}, $\widetilde D_{\zeta'}+\widetilde D_{-\zeta'}=\widetilde D_\zeta+\widetilde D_{-\zeta}$, and the right-hand side is reduced by Lemma \ref{lem:branch}(3),(4). Write $\widetilde D_{\zeta'}=a+c$, where $a$ consists of the components of $\widetilde D_{\zeta'}$ contained in $\widetilde D_\zeta$ and $c$ of those contained in $\widetilde D_{-\zeta}$. A common point of $a$ and $c$ lies in $\widetilde D_\zeta\cap\widetilde D_{-\zeta}=P_v$; but at each point of $P_v$ the curve $\widetilde D_{\zeta'}$ is smooth by Lemma \ref{lem:branch}(2), while $a$ and $c$ have no common component. So $a\cap c=\emptyset$, and by Lemma \ref{lem:connected} applied to $\zeta'$, $a=0$ or $c=0$. If $c=0$ then $\widetilde D_{\zeta'}\le\widetilde D_\zeta$; the two divisors are numerically equivalent, so their difference is effective and numerically trivial, hence zero. Then $\pi^*D_{\zeta'}=\pi^*D_\zeta$ and $D_{\zeta'}=D_\zeta$. Similarly $a=0$ gives $D_{\zeta'}=D_{-\zeta}$.
\end{proof}

\section{Proof of Theorem \ref{thm:main}}
Assume the theorem fails for $Y$, that is, $\rk C(x)\ge3$ for general $x\in Y$; then Proposition \ref{prop:split} applies. Let $\rho:\widehat Y\to Y^\nu$ be a resolution and
\[
\varphi:A\to\Pic^0(\widehat Y),\qquad a\mapsto(\nu\rho)^*\bigl(\cO(\Theta-a)\otimes\cO(-\Theta)\bigr),
\]
a homomorphism of abelian varieties. It is the composition of the isomorphism $A\to\Pic^0(A)$ given by the principal polarisation with the pull-back $\Pic^0(A)\to\Pic^0(\widehat Y)$, which is dual to the homomorphism from the Albanese variety of $\widehat Y$ to $A$; the image of the latter is the abelian subvariety generated by $Y$, of dimension $b\ge2$ because $Y$ is a surface. Hence $B:=A/\ker\varphi$ is an abelian variety of dimension $b\ge2$. Let $q:A\to B$ be the quotient map.

If $D_{\zeta'}=D_\zeta$ then $\varphi(\zeta')=\varphi(\zeta)$, and if $D_{\zeta'}=D_{-\zeta}$ then $\varphi(\zeta')=-\varphi(\zeta)$. By Proposition \ref{prop:split}, for general $v$ and all $\zeta,\zeta'\in\Gamma^{-1}(v)$,
\begin{equation}\label{eq:pm}
q(\zeta')=\pm\,q(\zeta).
\end{equation}

The image $q(\Theta)\subset B$ has dimension at least two: if $\ker\varphi$ is finite it is a divisor in $B$ and $b=g\ge3$; if $\ker\varphi$ has positive dimension then $\Theta$, being ample, meets every fibre of $q$, and $q(\Theta)=B$. Choose translation-invariant one-forms $\omega_1,\omega_2$ on $B$ whose wedge product $\eta=\omega_1\wedge\omega_2$ does not vanish identically on $q(\Theta)$. Let $\widetilde\Theta\to\Theta$ be a resolution on which $\Gamma$ becomes a morphism $\widetilde\Gamma:\widetilde\Theta\to\PP^{g-1}$, and let $\eta'$ be the pull-back of $\eta$ to $\widetilde\Theta$, a non-zero holomorphic two-form. The trace of $\eta'$ under the generically finite morphism $\widetilde\Gamma$ of smooth projective varieties is a holomorphic two-form on $\PP^{g-1}$ (see e.g.\ \cite{Gr}), hence zero. On the other hand, over a small open set $U\subset\PP^{g-1}$ of general points the map $\Gamma$ has $N$ local inverses $\sigma_1,\dots,\sigma_N$; we take $U$ connected. By \eqref{eq:pm} the connected complex manifold $U$ is the union of the two closed analytic subsets where $q\circ\sigma_i=q\circ\sigma_1$ and where $q\circ\sigma_i=-q\circ\sigma_1$, so $q\circ\sigma_i=\epsilon_i\,(q\circ\sigma_1)$ on $U$ with a constant sign $\epsilon_i=\pm1$. Since $\eta$ is invariant under $-1$,
\[
\operatorname{Tr}(\eta')|_U=\sum_{i=1}^N(q\circ\sigma_i)^*\eta=N\,(q\circ\sigma_1)^*\eta ,
\]
which is not identically zero because $\sigma_1^*\eta'=(q\circ\sigma_1)^*\eta$ and $\eta'\neq0$ on the open set $\sigma_1(U)$ for suitable $U$. This contradiction proves Theorem \ref{thm:main}. \qed

\section{A second proof of Corollary \ref{cor:main}}\label{sec:second}
In this section Theorem \ref{thm:G}, and with it the trisecant theorem of \cite{K}, is replaced by the following result.

\begin{theorem}[Schreieder \cite{S}, Theorem 1]\label{thm:S}
Let $(A,\Theta)$ be an indecomposable ppav of dimension $g$. If $\Theta=G+T$ for an irreducible curve $G$ and an irreducible subvariety $T$ of codimension two in $A$, then $(A,\Theta)$ is the Jacobian of a smooth curve, and $G$ and $T$ are translates of $W_1$ and $W_{g-2}$.
\end{theorem}

For $0\ne w\in T_0A$ let $\Theta_w$ be the divisor of $\partial_w\theta|_\Theta$, an effective Cartier divisor on $\Theta$ whose class as a cycle on $A$ is $\theta^2$, where $\theta$ also denotes the class of $\Theta$. For $w,V\in T_0A$ let $w\odot V$ be the symmetric matrix with $(w\odot V)(v,v)=v(w)v(V)$. The matrix $C(x)$ depends on a local trivialisation of $\cO(2\Theta)$ and is defined up to a non-zero factor; the conditions below are invariant under such factors, and in $C(x)=w\odot V(x)$ the vector $V(x)$ absorbs the factor. By \eqref{eq:identity} at $z=\zeta$, for $x\in\Bs(\G)$ and every $\zeta\in\Theta$, smooth or not,
\begin{equation}\label{eq:all}
\theta(\zeta+x)\,\theta(\zeta-x)=-2\,C(x)\bigl(\nabla\theta(\zeta),\nabla\theta(\zeta)\bigr).
\end{equation}

\begin{lemma}\label{lem:S}
Let $0\ne w\in T_0A$ and let $B\subset A$ be an abelian subvariety of positive dimension. Then the support of $\Theta_w$ is not invariant under translation by $B$.
\end{lemma}
\begin{proof}
Let $k=\dim B$, $\pi:A\to A/B$ the quotient and $h$ an ample class on $A/B$. If the support is invariant, so is each component $T_i$ of $\Theta_w$; then $k\le g-2$ and $\dim\pi(T_i)=g-2-k<g-k-1$, so $(\pi^*h)^{g-k-1}$ restricts to zero on $T_i$ and $[\Theta_w]\cdot(\pi^*h)^{g-k-1}\cdot\theta^{k-1}=0$. But $[\Theta_w]=\theta^2$, and $\theta^{k+1}\cdot(\pi^*h)^{g-k-1}>0$ because $\theta$ is ample and $(\pi^*h)^{g-k-1}$ is a non-zero nef class.
\end{proof}

\begin{proposition}\label{prop:P}
Let $(A,\Theta)$ be an indecomposable ppav of dimension $g\ge3$. Let $G\subset\Bs(\G)$ be an irreducible curve and $0\ne w\in T_0A$ such that for every $x\in G$ the coefficient matrix is of the form $C(x)=w\odot V(x)$ with $V(x)\in T_0A$. Then $\Theta=G+T$ or $\Theta=-G+T$ for an irreducible subvariety $T$ of dimension $g-2$, and $(A,\Theta)$ is a Jacobian.
\end{proposition}
\begin{proof}
Let $\zeta$ be a point of the support of $\Theta_w$. By \eqref{eq:all}, $\theta(\zeta+x)\theta(\zeta-x)=-2\,\partial_w\theta(\zeta)\,\partial_{V(x)}\theta(\zeta)=0$ for all $x\in G$. As $G$ is irreducible, one of the factors vanishes identically on $G$: $G+\zeta\subset\Theta$ or $-G+\zeta\subset\Theta$. The sets $T(\pm G)=\{a\in A:\pm G+a\subset\Theta\}$ are closed, so each irreducible component of $\Theta_w$ lies in $T(G)$ or in $T(-G)$. Let $B$ be the abelian subvariety generated by $G-G$. By Lemma \ref{lem:S} some component $T$ of $\Theta_w$ is not invariant under $B$; say $T\subset T(G)$, so $G+T\subset\Theta$. If $\dim(G+T)=g-2$, then $y+T=G+T$ for all $y\in G$, so $T$ is invariant under $G-G$ and hence under $B$, which is excluded. So $G+T$ is an irreducible closed subset of dimension $g-1$ of the irreducible divisor $\Theta$, and $\Theta=G+T$. The case $T\subset T(-G)$ is the same with $-G$. Now apply Theorem \ref{thm:S}.
\end{proof}

For the Jacobian of a curve $C$ and a point $q\in C$, the curve $G=C-q$ satisfies the hypothesis with $w$ the tangent direction of $C$ at $q$, and $\Theta=(C-q)+(W_{g-2}+q)$ up to translation.

\begin{theorem}\label{thm:N}
Let $(A,\Theta)$ be an indecomposable ppav of dimension $g\ge3$ and let $Y\subset\Bs(\G)$ be an irreducible surface with $\rk C(x)\le2$ for general $x\in Y$. Then $Y$ contains a curve $G$ as in Proposition \ref{prop:P}. In particular $(A,\Theta)$ is a Jacobian.
\end{theorem}
\begin{proof}
We use the notation of Section 3; Corollary \ref{cor:delta} holds for every base surface. We assume that $Y$ contains no curve as in Proposition \ref{prop:P} and derive a contradiction.

\emph{Step 1: $\Delta_v$ has no fixed component.} Suppose a curve $E\subset Y^\nu$ is contained in $\Delta_v$ for general $v$. Then for general $\zeta\in\Theta$ the curve $\nu(E)$ lies in $\Theta-\zeta$ or in $\Theta+\zeta$. So $\Theta$ is the union of the closed sets $\{\zeta:\nu(E)+\zeta\subset\Theta\}$ and $\{\zeta:\nu(E)-\zeta\subset\Theta\}$, and one of them is $\Theta$; then $\Theta$ is invariant under translation by the differences of points of $\nu(E)$, which is absurd.

\emph{Step 2: generic rank two.} Let $Y^\circ\subset Y^\nu$ be a smooth open subset, whose complement is a finite union of curves and points, lying over $Y\setminus\{0\}$ and on which $\rk C(x)=2$. A symmetric matrix of rank two is $U\odot V$ for two distinct points $U,V$ of $\PP(T_0A)$, unique up to order. Let $p:\widetilde Y\to Y^\circ$ be the \'etale double cover parametrising the orderings, with its involution $\iota$ and the morphisms $U$, $V=U\circ\iota:\widetilde Y\to\PP(T_0A)$. For $v\in\PP^{g-1}$ let $H_v\subset\PP(T_0A)$ be the hyperplane $v=0$. Then $p^*(\Delta_v|_{Y^\circ})=U^*H_v+V^*H_v$, and by Step 1, for general $v$, $\Delta_v$ is the closure of its restriction to $Y^\circ$.

If the image of $U$ on some irreducible component of $\widetilde Y$ has dimension at most one, there is an irreducible curve $E$ in that component on which $U$ is constant, equal to $w$ say; the closure $G$ of $\nu p(E)$ in $A$ is then a curve with $C(x)=w\odot V(x)$ for $x\in G$, which we excluded. So $U$ and $V$ have two-dimensional image on each component, and by Bertini's theorem \cite[Th\'eor\`eme 6.3]{J} the divisors $U^*H_v$, $V^*H_v$ are reduced, and irreducible on each component of $\widetilde Y$, for general $v$. Moreover $U^*H_v$ and $V^*H_v$ have no common component for general $v$: since $U(y)\ne V(y)$ for every $y\in\widetilde Y$, the hyperplanes through both points form a family of dimension $g-3$, so the set of pairs $(y,v)$ with $v(U(y))=v(V(y))=0$ has dimension at most $g-1$ and its fibre over a general $v$ is finite.

If $\widetilde Y$ is irreducible, $U^*H_v\ne\iota(U^*H_v)=V^*H_v$ for general $v$; so $\Delta_v$, the closure of $p(U^*H_v)$, is irreducible and reduced. This contradicts $\Delta_v=D_\zeta+D_{-\zeta}$ with two non-zero effective summands.

If $\widetilde Y$ is the union of two copies of $Y^\circ$, then $U$ and $V$ are defined on $Y^\circ$ and $\Delta_v=A_v+B_v$ with $A_v$, $B_v$ the closures of $U^*H_v$, $V^*H_v$, two different reduced and irreducible curves. Hence $\{D_\zeta,D_{-\zeta}\}=\{A_v,B_v\}$ for every $\zeta\in\Gamma^{-1}(v)$, so that $D_{\zeta'}=D_\zeta$ or $D_{\zeta'}=D_{-\zeta}$ for $\zeta,\zeta'\in\Gamma^{-1}(v)$. This is the conclusion of Proposition \ref{prop:split}, and the argument of Section 5, which uses only this conclusion, gives a contradiction.

\emph{Step 3: generic rank one.} Now $C(x)=U(x)\otimes U(x)$ on a smooth open subset $Y^\circ$ as above, with a morphism $U:Y^\circ\to\PP(T_0A)$, and $\Delta_v$ is the closure of $2\,U^*H_v$. A curve on which $U$ is constant, equal to the class of $w$, gives a curve $G$ with $C(x)=\lambda(x)\,w\odot w=w\odot V(x)$, $V(x)=\lambda(x)w$, which we excluded. So the image of $U$ is a surface, $U^*H_v$ is reduced and irreducible for general $v$, and $D_\zeta=D_{-\zeta}$ is its closure for every $\zeta\in\Gamma^{-1}(v)$. Again $D_{\zeta'}=D_\zeta$ on Gauss fibres, and Section 5 gives a contradiction.
\end{proof}

Theorem \ref{thm:main} and Theorem \ref{thm:N} together prove Corollary \ref{cor:main} again. The inputs of this second proof are Riemann's addition formula, the Gauss map, the Hodge index theorem, the trace of holomorphic forms, Bertini's theorem and Theorem \ref{thm:S}; the proof of the latter in \cite{S} uses the theorem of Ein and Lazarsfeld \cite{EL} and the criterion of Matsusaka and Hoyt, and no trisecants.

\section{Remarks}
\begin{remark}[Jacobians]\label{rem:jac}
Let $A$ be the Jacobian of a non-hyperelliptic curve $C$ of genus $g$ and $Y=C-C$. For $x=p-q$ with $p\neq q$ the coefficient matrix is the symmetric product of the points $p,q$ of the canonical curve, of rank two, and $C(x)(v,v)$ is a multiple of $v(p)v(q)$. A general canonical divisor has distinct zeros, so $\overline{\mathcal K}=\PP^{g-1}$ and Proposition \ref{prop:origin} does not apply. Indeed, let $\zeta\in\Theta$ correspond to an effective divisor $E$ of degree $g-1$ with residual $E'$, where $E+E'$ is the canonical divisor cut by $v$. Under the difference map $d:C\times C\to Y$, which contracts the diagonal $\Delta_C$ to $0$,
\[
d^*D_\zeta=\Delta_C+C\times E+E'\times C,\qquad d^*D_{-\zeta}=\Delta_C+C\times E'+E\times C,
\]
and the strict transforms $C\times E+E'\times C$ and $C\times E'+E\times C$ meet in many points away from the diagonal. The $N=\binom{2g-2}{g-1}$ points of the Gauss fibre over $v$ are the ordered splittings $(E,E')$ of the canonical divisor into two halves; exchanging $E$ and $E'$ exchanges $D_\zeta$ and $D_{-\zeta}$, so there are $N/2$ different decompositions of $\Delta_v$. The proof shows that this behaviour is only possible when the rank drops.
\end{remark}

\begin{remark}[what is not claimed]
The argument concerns surfaces. It says nothing about isolated base points or base curves; isolated non-zero base points occur on non-Jacobians \cite{G2}. For an indecomposable non-Jacobian ppav the results above give $\dim\Bs(\G)\le1$. Proposition \ref{prop:P} concerns base curves, but only those along which the coefficient matrix has a constant factor.
\end{remark}

\begin{remark}[the origin]
Proposition \ref{prop:origin} shows that a base surface on which the rank is generically at least three would pass through the origin, and that $\Theta^2\cdot Y$ would be the local intersection number of $Y$ with $\Theta-\zeta$ and $\Theta+\zeta$ at $0$. The proof of the theorem does not use these numbers.
\end{remark}

\begin{remark}[inputs]
Besides Theorem \ref{thm:G}, which rests on Krichever's characterisation of Jacobians by a semidegenerate trisecant \cite{K}, the first proof of Corollary \ref{cor:main} uses Riemann's addition formula, elementary properties of the Gauss map, the Hodge index theorem, the trace of holomorphic forms, and the normality of $\Theta$ \cite{EL} (in Lemma \ref{lem:rankone}). The second proof (Section \ref{sec:second}) replaces Theorem \ref{thm:G} by Theorem \ref{thm:S}.
\end{remark}

\begin{remark}[a shorter route to Corollary \ref{cor:main}]\label{rem:short}
To prove Corollary \ref{cor:main} one may argue by contradiction from the start. Let $(A,\Theta)$ be indecomposable and not a Jacobian. By Theorem \ref{thm:G}, and the remark following it for rank one, every non-zero point of $\Bs(\G)$ has coefficient matrix of rank at least three. So on a base surface $Y$ there are no points of rank one or two outside the origin: in Lemma \ref{lem:K} the set $\mathcal K$ has dimension at most $g-2$ by the first count alone, and in the proof of Proposition \ref{prop:origin} the set $R_1$ is empty, so that Lemma \ref{lem:rankone} is not needed. Sections 4 and 5 then give the contradiction. This route uses Lemmas \ref{lem:unram}, \ref{lem:fibre}, Corollary \ref{cor:delta}, Lemma \ref{lem:K}, Proposition \ref{prop:origin}, Section 4 and Section 5 only. Lemma \ref{lem:rankone} is needed for Theorem \ref{thm:main} as stated, for an arbitrary indecomposable ppav, and for the second proof in Section \ref{sec:second}.
\end{remark}

\end{document}